\documentclass[11pt,a4paper]{article}
\usepackage[margin=20mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\usepackage{tikz}
\hypersetup{pdftitle={Lattice points in Minkowski sums of smooth three-dimensional polytopes with a common normal fan},pdfauthor={Ziyang Zhou}}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\D}{\Delta}
\newtheorem{theorem}{Theorem}
\newtheorem{conjecture}{Conjecture}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{Lattice points in Minkowski sums of smooth\\three-dimensional polytopes with a common normal fan}
\author{Ziyang Zhou\\ Jimei University, Xiamen, Fujian, China\\ \texttt{hfllty0712@gmail.com}}
\date{}
\begin{document}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\maketitle
\begin{abstract}
We prove that every lattice point in the Minkowski sum of two full-dimensional lattice polytopes with a common smooth normal fan in dimension at most three is a sum of lattice points in the two summands. This establishes the ample--ample case of Oda's multiplication question for smooth projective toric threefolds. We prove a lattice covering theorem for weighted zonotopes in arbitrary dimension under a rank condition and apply it to Minkowski averages of parallelepipeds at corresponding vertices. In dimension three, parallel sections treat polytopes with vertices on two parallel supporting planes. A tangent-cone argument and a shear at unimodular triangular facets provide the remaining local boxes. The same local criterion also establishes the common-fan case of Oda's conjecture for deeply smooth lattice polytopes in arbitrary dimension.
\end{abstract}
\noindent\textbf{Keywords}\quad Lattice polytopes, Minkowski sums, Oda's question, lattice coverings.\\
\textbf{MSC 2020}\quad 52B20, 14M25, 52C07.

\section{Introduction}
Let $M$ be a lattice of rank $d$, with dual lattice $N=\operatorname{Hom}(M,\Z)$, and put $M_{\R}=M\otimes_{\Z}\R$ and $N_{\R}=N\otimes_{\Z}\R$. A full-dimensional lattice polytope in $M_{\R}$ is \emph{smooth} if the primitive edge directions pointing into the polytope at each vertex form a basis of $M$. We use outer normal fans. For lattice polytopes $P,Q\subset M_{\R}$, we say that the pair $(P,Q)$ has the \emph{integer decomposition property} (IDP) if
\begin{equation}\label{eq:idp}
 (P+Q)\cap M=(P\cap M)+(Q\cap M).
\end{equation}
For $P=Q$, this is the degree-two instance of the usual IDP of a lattice polytope, which requires decomposition in every positive integral dilate.

\begin{conjecture}[Oda \cite{Oda}]\label{conj:oda}
Let $P,Q\subset M_{\R}$ be lattice polytopes such that $P$ is full-dimensional and smooth and the normal fan of $P$ refines that of $Q$. Then $(P,Q)$ is IDP.
\end{conjecture}

We establish the common-fan case in dimension three.

\begin{theorem}\label{thm:main}
Let $1\le d\le3$. If $P,Q\subset M_{\R}$ are full-dimensional lattice polytopes with a common smooth normal fan, then
\[
                     (P+Q)\cap M=(P\cap M)+(Q\cap M).
\]
\end{theorem}

Fakhruddin \cite{Fak} proved Conjecture~\ref{conj:oda} in dimension two. Haase, Nill, Paffenholz and Santos \cite{HNPS} proved the stronger planar statement that $(P,Q)$ is IDP for lattice polygons whose normal fans satisfy the refinement hypothesis, without requiring smoothness of $P$. In dimension three, the IDP for individual smooth lattice polytopes has been established in \cite{CL,Mic}; in particular, these results imply Theorem~\ref{thm:main} when $P=Q$. Earlier, Ogata \cite{Ogata} proved normal generation under conditions on the adjoint bundle, and Xin \cite{Xin} obtained finiteness results for multiplication maps. Theorem~\ref{thm:main} lies between the individual-polytope result and the full Oda conjecture: the two summands may vary independently, but their normal fans must coincide.

\paragraph{Toric motivation.}
Oda's conjecture is motivated by toric geometry and is described in \cite{CL} as one of its central conjectures. On a smooth projective toric variety $X$, the lattice polytopes $P,Q$ associated to ample line bundles $\mathcal L,\mathcal A$ have the fan of $X$ as their common normal fan. In the monomial bases, multiplication of sections
\[
 H^0(X,\mathcal L)\otimes H^0(X,\mathcal A)
 \longrightarrow H^0(X,\mathcal L\otimes\mathcal A)
\]
adds lattice points. Thus Theorem~\ref{thm:main} gives surjectivity for two ample line bundles in dimension at most three. Replacing the ampleness assumption on $\mathcal A$ by nefness allows the normal fan of $Q$ to be a coarsening of that of $P$ (and allows $Q$ to have smaller dimension).

\paragraph{Proof strategy.}
For $z\in(P+Q)\cap M$, an integral decomposition of $z$ is equivalent to the existence of a lattice point in the fiber $K_z=P\cap(z-Q)$, as in \cite{HNPS}. For targets to which the covering argument applies, we seek a subset of $K_z$ that meets every lattice coset. Convex Minkowski averages of suitable local boxes have this property, even when their directions differ.

The proof separates the lattice argument from the polytope geometry. Theorem~\ref{thm:rank} uses a greedy basis and a log-determinant estimate to choose a metric controlling the coefficients of a nearest-lattice-point residual. Lemma~\ref{lem:local} then combines local boxes into a subset of the fiber, provided their opposite corners obey the target's facet-slack bounds. Both steps work in arbitrary dimension.

After recalling and proving the known planar case, we apply the section identity in Lemma~\ref{lem:section} to prismatoids (polytopes whose vertices lie on two parallel supporting planes). When their top faces have smaller dimension, the integral slacks of an interior target permit both sections to be chosen below the top (Lemma~\ref{lem:two}). For the remaining three-dimensional polytopes, the tangent-cone argument of Lemma~\ref{lem:ordinary} shows that the corner unit cube fits unless the vertex lies on a unimodular triangular facet. At such a facet, Lemma~\ref{lem:shear} constructs a sheared box requiring one extra unit of slack in the height direction. Boundary targets and targets at depth one from a unimodular triangular facet are handled separately by planar decomposition. These are the steps that use the low-dimensional geometry.

\section{A covering theorem and a local criterion}
A set $K\subseteq M_{\R}$ \emph{covers modulo $M$} if $K+M=M_{\R}$; equivalently, $K$ contains a fundamental domain for the translation action of $M$, in the sense of a set of representatives of all cosets in $M_{\R}/M$. No convexity assumption on the choice of representatives is needed. Identify $M$ with $\Z^d$ for the next proof. We adapt the determinant argument of Alon, Buci\'c and Davies \cite{ABD} to weighted generators, allowing repeated directions. We choose a positive definite metric in which the residual from a nearest lattice point has coefficients controlled by the weights. The rank condition gives a lower bound on the log-determinant objective used to select the metric.

\begin{theorem}\label{thm:rank}
Let $v_1,\ldots,v_n\in M$ and $w_1,\ldots,w_n>0$. Suppose that for every proper linear subspace $W\subset M_{\R}$,
\begin{equation}\label{eq:rank}
                       \sum_{i:v_i\notin W}w_i\ge d-\dim W .
\end{equation}
Then the zonotope $Z=\sum_i[-w_iv_i/2,w_iv_i/2]$ covers modulo $M$.
\end{theorem}
\begin{proof}
For $s\in(0,1]^n$ set
\[
 A(s)=\sum_{i=1}^n s_iv_iv_i^{\mathsf T},\qquad
 F(s)=\log\det A(s)-\sum_{i=1}^n w_i\log s_i.
\]
The vectors span $M_{\R}$ by \eqref{eq:rank}, so $A(s)$ is positive definite. We first show that $F(s)\ge0$. For this purpose simultaneously relabel the triples $(s_i,v_i,w_i)$ so that $0=c_0\le c_1\le\cdots\le c_n$, where $c_i=-\log s_i$. Select a basis greedily in this order, retaining each vector outside the span of those already retained. Let $I$ index the resulting basis. Before step $j$, the retained vectors span $W_j=\operatorname{span}\{v_i:i<j\}$, and exactly $d-\dim W_j$ basis vectors remain to be chosen. Every vector outside $W_j$ has index at least $j$, so \eqref{eq:rank} gives $d-\dim W_j\le\sum_{i\ge j}w_i$ (also when $W_j=M_{\R}$). Consequently,
\[
\begin{aligned}
 \sum_{i\in I}c_i
 &=\sum_{j=1}^n(c_j-c_{j-1})(d-\dim W_j)\\
 &\le\sum_{j=1}^n(c_j-c_{j-1})\sum_{i\ge j}w_i
 =\sum_i w_ic_i.
\end{aligned}
\]
The term of the Cauchy--Binet expansion of $\det A(s)$ indexed by $I$ is at least $\prod_{i\in I}s_i$, since the basis determinant is a nonzero integer. Taking logarithms proves $F(s)\ge0$.

Return to the original indexing. For $\delta>0$, choose $s^{(\delta)}$ with $F(s^{(\delta)})<\inf F+\delta^2$, where the infimum is taken over $(0,1]^n$. Write $A_\delta=A(s^{(\delta)})$ and $\ell_{i,\delta}=s_i^{(\delta)}v_i^{\mathsf T}A_\delta^{-1}v_i$. For each $i$, let $s^{(\delta,i)}$ be obtained from the same $s^{(\delta)}$ by replacing its $i$th coordinate by $s_i^{(\delta)}/(1+\delta)$. By the matrix determinant lemma and $\log(1+t)\le t$ for $t>-1$,
\[
\begin{aligned}
 -\delta^2<F(s^{(\delta,i)})-F(s^{(\delta)})
 &=\log\left(1-\frac{\delta\ell_{i,\delta}}{1+\delta}\right)+w_i\log(1+\delta)\\
 &\le-\frac{\delta\ell_{i,\delta}}{1+\delta}+w_i\delta.
\end{aligned}
\]
Thus $\ell_{i,\delta}\le(w_i+\delta)(1+\delta)$ for every $i$, with the same matrix $A_\delta$.

For fixed $x\in\R^d$ choose $m_\delta\in\Z^d$ nearest to $x$ in the metric defined by $A_\delta^{-1}$ and put $r_\delta=x-m_\delta$. Comparing $m_\delta$ with $m_\delta\pm v_i$ gives $2|v_i^{\mathsf T}A_\delta^{-1}r_\delta|\le v_i^{\mathsf T}A_\delta^{-1}v_i$. Hence
\[
 r_\delta=A_\delta A_\delta^{-1}r_\delta=\sum_i a_{i,\delta}v_i,\qquad
 a_{i,\delta}=s_i^{(\delta)}v_i^{\mathsf T}A_\delta^{-1}r_\delta,
\]
where $|a_{i,\delta}|\le\tfrac12(w_i+\delta)(1+\delta)$. Along a sequence $\delta\downarrow0$, the coefficients stay bounded, so the integer vectors $m_\delta$ range over a finite set. Pass to a subsequence on which $m_\delta=m$ is fixed and all coefficients converge. Their limits have absolute values at most $w_i/2$, giving $x-m\in Z$.
\end{proof}

For a finite family of zonotopes $B_j=\sum_{i=1}^{n_j}[0,w_{j,i}v_{j,i}]$ satisfying \eqref{eq:rank} separately, and convex weights $\lambda_j$, their Minkowski average has generators indexed by pairs $(j,i)$ with weights $\lambda_jw_{j,i}$ (omit $\lambda_j=0$). For every proper subspace $W$,
\[
 \sum_j\lambda_j\sum_{i:v_{j,i}\notin W}w_{j,i}\ge\sum_j\lambda_j(d-\dim W)=d-\dim W.
\]
Thus the average covers modulo $M$, by Theorem~\ref{thm:rank} and translation invariance. In particular this applies to full-dimensional lattice parallelepipeds, since at least $d-\dim W$ of $d$ independent generators lie outside $W$.

\paragraph{Matroid interpretation.}
Allowing zero weights, let $\mathcal B$ be the convex hull of the incidence vectors of the bases of the vector matroid on $\{1,\ldots,n\}$ defined by the generators $v_i$. Condition \eqref{eq:rank} is equivalent to $w\in\mathcal B+\R_{\ge0}^n$: indeed, the greedy estimate in the proof gives, for each nonnegative cost vector $c$, a basis of cost at most $c\cdot w$, and separation gives the claimed inclusion. The converse follows from the rank bound for each basis. If $\sum_i w_i=d$, this reduces to $w\in\mathcal B$; the corresponding centered zonotope is then a convex Minkowski average of centered basis parallelepipeds.

We next explain how boxes at corresponding vertices can be combined. The opposite corners of these boxes yield points whose convex hull contains the target $z$; central symmetry then turns the same convex combination into a subset of the decomposition fiber.

For a polytope $L$ and $u\in N_{\R}$, write $h_L(u)=\max_{x\in L}u(x)$. For a maximal cone $\sigma$ of the common fan, let $p_\sigma,q_\sigma$ be the corresponding vertices and $\sigma(1)$ the primitive generators of its rays.
\begin{lemma}\label{lem:local}
Let $P,Q\subset M_{\R}$ be full-dimensional lattice polytopes with a common normal fan. For $z\in P+Q$ put $d_u=h_P(u)+h_Q(u)-u(z)$. Suppose that for each $\sigma$ there is a zonotope $B_\sigma=\sum_{i=1}^{n_\sigma}[0,w_{\sigma,i}v_{\sigma,i}]$ with $v_{\sigma,i}\in M$ and $w_{\sigma,i}>0$ satisfying \eqref{eq:rank} for that $\sigma$, with $D_\sigma=\sum_{i=1}^{n_\sigma}w_{\sigma,i}v_{\sigma,i}$, such that
\[
 p_\sigma+B_\sigma\subseteq P,\qquad q_\sigma+B_\sigma\subseteq Q,\qquad
 -u(D_\sigma)\le d_u\quad(u\in\sigma(1)).
\]
Then $K_z=P\cap(z-Q)$ covers modulo $M$. In particular, if $z\in M$, it decomposes integrally.
\end{lemma}
\begin{proof}
Put $c_\sigma=p_\sigma+q_\sigma+D_\sigma$. The inequalities give $u(z)\le u(c_\sigma)$ on the rays of $\sigma$, hence throughout $\sigma$ by linearity. The fan is complete, so no linear functional strictly separates $z$ from $\conv\{c_\sigma\}$. Thus $z=\sum_\sigma\lambda_\sigma c_\sigma$ for convex weights $\lambda_\sigma$. Since $D_\sigma-B_\sigma=B_\sigma$, we have
\[
              \sum_\sigma\lambda_\sigma(p_\sigma+B_\sigma)\subseteq P\cap(z-Q).
\]
Indeed, subtracting any point of the left-hand side from $z$ gives a convex combination of points in $q_\sigma+B_\sigma$. The inclusion and the weighted-average observation following Theorem~\ref{thm:rank}, with weights $\lambda_\sigma w_{\sigma,i}$ indexed by $(\sigma,i)$, give the claim.
\end{proof}

\section{Planar decomposition and parallel sections}
At a smooth vertex take the primitive inward edge directions as coordinates, with the vertex as origin. The polytope lies in the nonnegative orthant, and the coordinates are the slacks of the incident facets with respect to their primitive outer normals. Corresponding vertices use the same basis. Every face is smooth in its affine lattice, since its edge basis extends to a lattice basis. Write $\D_k=\conv(0,e_1,\ldots,e_k)$.

\paragraph{Corner squares.}
A lattice polygon in the nonnegative quadrant containing $0,e_1,e_2$ but missing $(1,1)$ must be a triangle on the axes with an intercept equal to one. Indeed, a vertex $(a,b)$ with $a\ge b\ge1$ would give
\[
 (1,1)=\tfrac1a(a,b)+(1-b/a)e_2+\tfrac{b-1}{a}0,
\]
and the other order is symmetric. Thus all vertices lie on the axes, and two intercepts of at least two would also give $(1,1)$. For a smooth axis triangle the intercepts agree, since smoothness at the two nonzero vertices forces both entries of the primitive outer normal to the opposite side to be one. Hence only a unimodular triangle can lack a corner square at a smooth polygon vertex.

The cases $d=1,2$ of Theorem~\ref{thm:main} are already known (see \cite{Fak,HNPS} for the planar case); we include a direct proof for completeness.

\begin{proof}[Proof of Theorem~\ref{thm:main} in dimensions one and two]
Intervals split integrally, which also settles planar targets on corresponding exposed edges. If one polygon is a triangle, so is the other, and the common fan gives lattice translates of $a\D_2$ and $b\D_2$ in a common basis. For a lattice point of $(a+b)\D_2$ with coordinate sum $m$, assign $\min(a,m)$ of its coordinate units to the first summand and the rest to the second. For nontriangular polygons, both summands contain every corner unit square. An interior lattice target has $d_u\ge1$ for every primitive outer facet normal, so Lemma~\ref{lem:local} applies with these squares.
\end{proof}

The planar case also treats certain three-dimensional targets by splitting their integral heights. The following identity describes the sections before any edge leaving a facet has ended; the section fans agree with the base fans throughout this range, except possibly at its endpoint.

Let $F$ be a facet of a smooth lattice polytope $L$ with primitive outer normal $u$. Write $L_s^u=\{x\in L:h_L(u)-u(x)=s\}$. We compare section normal fans in the common dual space of $\ker u$, using lattice translations between the affine spaces at integer heights. At each vertex $v$ of $F$ (with vertex set $V(F)$), let $g_v$ be the primitive step along the unique edge leaving $F$. Denote the minimum lattice length of these edges by $r_L(u)$.

\begin{lemma}\label{lem:section}
For $0\le s\le r_L(u)$,
\begin{equation}\label{eq:section}
                  L_s^u=\conv\{v+sg_v:v\in V(F)\}.
\end{equation}
The section is a lattice polytope at integer heights. Its normal fan agrees with that of $F$ for $s<r_L(u)$ and may coarsen at $s=r_L(u)$, allowing cones with lineality if the section drops dimension. For corresponding facets of $P,Q$ with a common smooth normal fan, using the respective heights, we have
\begin{equation}\label{eq:sumsection}
             (P+Q)^u_{s+t}=P_s^u+Q_t^u\qquad(0\le s\le r_P(u),\ 0\le t\le r_Q(u)).
\end{equation}
\end{lemma}
\begin{proof}
Smoothness gives $-u(g_v)=1$. The other incident facet normals at $v$ restrict to generators of the normal cone of $F$ at $v$. Their inequalities remain tight at $v+sg_v$, which therefore maximizes every functional in that cone on $L_s^u$. These cones cover the dual of the section space, proving \eqref{eq:section}. For $0<s<r_L(u)$ the point is interior to its leaving edge, so exactly the same restricted normals generate its section cone. At the endpoint cones may merge.

Corresponding edges of $P,Q$ have the same primitive direction and their lengths add in $P+Q$. Hence $r_{P+Q}(u)\ge r_P(u)+r_Q(u)$. Index corresponding base vertices by $\alpha$, writing $p_\alpha,q_\alpha$ for the vertices and $g_\alpha$ for their common primitive leaving direction. The point in \eqref{eq:section} for the sum is $(p_\alpha+q_\alpha)+(s+t)g_\alpha=(p_\alpha+sg_\alpha)+(q_\alpha+tg_\alpha)$. Taking the convex hull over $\alpha$ gives $(P+Q)^u_{s+t}\subseteq P_s^u+Q_t^u$. The reverse inclusion follows by adding heights.
\end{proof}

\begin{lemma}\label{lem:two}
In dimension three, Theorem~\ref{thm:main} holds if either summand is a prismatoid whose vertices lie on a facet and its opposite parallel supporting plane.
\end{lemma}
\begin{proof}
Boundary targets split on corresponding facets by the planar case. Let $z$ be an interior lattice target. Write $u$ for the primitive outer normal of the given base facet and $H_L=h_L(u)+h_L(-u)$ for the full height of $L=P,Q$. The common fan preserves membership of corresponding vertices in the faces exposed by $u$ and $-u$, so both summands satisfy the hypothesis. Every edge leaving the base reaches the opposite supporting plane; in particular $r_L(u)=H_L$.

Put $H_z=d_u$. By \eqref{eq:sumsection} it suffices to split $H_z=s+t$ into integral heights at which both sections have the common smooth planar fan of the bases. If the top exposed faces are facets, each top vertex has exactly one edge to the base, so the leaving edges match the two vertex sets bijectively and no normal cones merge at the top. Any integral split with $0\le s\le H_P$ and $0\le t\le H_Q$ works, and the planar case gives the decomposition after lattice translations of the section planes.

Otherwise the two top faces have dimension at most one. Choose a maximal cone of the common fan containing $-u$, with primitive generators $u_1,u_2,u_3$. Write $-u=\sum_i c_i u_i$. Smoothness gives $c_i\in\Z_{\ge0}$, and at least two are positive, since $-u$ is primitive and does not generate a facet ray. Both support functions are linear on this cone. As $z$ is an interior lattice point, every $d_{u_i}\ge1$, whence
\[
 H_P+H_Q-H_z=d_{-u}=\sum_i c_i d_{u_i}\ge2.
\]
Take $s=\min\{H_z,H_P-1\}$ and $t=H_z-s$. Then $0\le s<H_P$ and $0\le t<H_Q$. By Lemma~\ref{lem:section}, both sections have the common smooth planar fan. The planar case, applied after lattice translations of the section planes, gives the decomposition.
\end{proof}

\paragraph{Remark (alternative proof of Lemma~\ref{lem:two}).}
Haase, Nill, Paffenholz and Santos \cite[Theorem~1.1]{HNPS} prove planar lattice-point decomposition whenever the normal fan of the first lattice polygon refines that of the second; their result also applies when the second summand is a segment. Thus for an interior target in Lemma~\ref{lem:two}, one may simply take $s=\min\{H_z,H_P\}$ and $t=H_z-s$. Since $H_z<H_P+H_Q$, at least one section is below its top and has the base fan, while the other section has the same fan or a coarsening by Lemma~\ref{lem:section}. The sections are lattice polytopes and their sum is the target section by \eqref{eq:sumsection}. After lattice translations and, if necessary, interchanging the two summands, \cite[Theorem~1.1]{HNPS} gives the required decomposition (a point section is immediate). This avoids the extra slack argument for degenerate top faces. The proof above is retained to keep the argument self-contained.

\section{Parallelepipeds at corresponding vertices}
We now assume $d=3$ and exclude the case of Lemma~\ref{lem:two}. The maximum primitive height from every facet of either summand is then at least two. For an interior lattice target every facet slack $d_u$ is at least one. Thus the unit cube in corner coordinates automatically meets the opposite-corner bound of Lemma~\ref{lem:local}, provided it lies in both summands. Requiring such a cube at every vertex is precisely the deep smoothness condition of Crespo, Pelayo and Santos \cite{CPS}; see Corollary~\ref{cor:deep} below. The next lemma uses a linear inequality valid on a tangent cone to show that a missing cube forces the excluded two-level case unless the vertex lies on a unimodular triangular facet.

\begin{lemma}\label{lem:ordinary}
Under the standing assumptions of this section, if a vertex lies on no unimodular triangular facet, the polytope contains the unit cube in the corresponding corner coordinates.
\end{lemma}
\begin{proof}
Write $L$ for the polytope. Its three coordinate facets contain their corner squares, so all the vertices of the unit cube except possibly $(1,1,1)$ belong to $L$. If the cube is missing, some facet inequality $a_1x_1+a_2x_2+a_3x_3\le h$ cuts off $(1,1,1)$. Testing it on the three points $e_i+e_j$ with $i<j$ shows that all $a_i>0$. Relabel so that $a_1$ is largest. For $j=2,3$ we have $2a_1+a_j\ge a_1+a_2+a_3>h$. Thus every lattice point of $L$ with $x_j=1$ has $x_1\le1$.

For each $j\in\{2,3\}$, choose a vertex $v^{(j)}$ maximizing $x_1$ on the facet $x_j=0$, and put $A_j=x_1(v^{(j)})\ge1$. We claim that
\[
 x_1+(A_j-1)x_j\le A_j
\]
holds on $L$. It holds with equality at $v^{(j)}$ and holds at the first lattice point after $v^{(j)}$ along each incident edge: for edges in the facet this follows from maximality, and for the unique leaving edge it follows because smoothness gives $x_j=1$ at that point, where $x_1\le1$. The tangent cone at $v^{(j)}$ is generated by these edge directions, so the claimed linear inequality holds throughout $L$. Since $\max_L x_1\ge2$, we have $A_j\ne1$. Since $\max_L x_j\ge2$ and $x_1\ge0$, the inequality gives $2(A_j-1)\le A_j$. As $A_j$ is an integer, $A_j=2$. Applying this argument for both $j$ yields
\[
 x_1+x_2\le2,\qquad x_1+x_3\le2.
\]
Since $\max_L x_1\ge2$, these bounds force $2e_1$ to be the unique maximizer of $x_1$. At $2e_1$ the slacks $x_2,x_3$ are two of the smooth corner coordinates. The edge on the $x_1$-axis has primitive inward direction $-e_1$; the other two primitive edge steps are $(-p,1,0)$ and $(-q,0,1)$ for integers $p,q$. The preceding bounds force $p,q\ge1$. Hence $x_1+x_2+x_3$ cannot increase along any edge from $2e_1$, so it is at most two on $L$. By nonnegativity of all coordinates and $\max_L x_i\ge2$ for each $i$, we obtain $2e_i\in L$ for $i=1,2,3$. Together with $0\in L$ this gives $L=2\D_3$. Its vertices lie on $x_1=0$ or $x_1=2$, contrary to the standing assumption.
\end{proof}

A unimodular triangular facet does not contain the base square of a unit cube. We instead shear one generator into the direction leaving that facet. The cost is to increase one coordinate of the opposite corner from one to two; targets at depth one in such a facet will be treated separately.

\begin{lemma}\label{lem:shear}
Under the standing assumptions of this section, take corresponding vertices $p_\sigma,q_\sigma$ and common corner coordinates $(x,y,t)$ for $P-p_\sigma,Q-q_\sigma$. Suppose the base $x=0$ is a unimodular triangle in at least one summand. For $L=P,Q$, the three facets adjacent to the base of the translated $L$ have inequalities
\begin{equation}\label{eq:triangle}
                  y,t\ge0,\qquad y+t\le a_L+bx,
\end{equation}
where $a_L\ge1$ is an integer, equal to one for at least one summand, and $b\ge1$ is a common integer. The sections at $x=0,1$ are the triangles $a_L\D_2,(a_L+b)\D_2$ in $(y,t)$ coordinates. After possibly exchanging $y,t$, both translated summands contain
\[
 B_\sigma=[0,e_x]+[0,e_x+e_y]+[0,e_t].
\]
\end{lemma}
\begin{proof}
For the proof, retain the names $P,Q,L$ for the translated summands. Their corresponding triangular bases have the same normal fan in the base plane, so each is a triangle of integer size $a_L$. The two coordinate side facets give $y,t\ge0$. The third primitive normal has the form $(-b,k,k)$ with $k=1$ by smoothness at a nonzero base vertex. The common fan fixes $b\in\Z$, proving the form \eqref{eq:triangle}. In the summand with $a_L=1$, any $b\le0$ forces $y\le1$, contrary to $\max_L y\ge2$. Thus $b\ge1$. The section at $x=1$ (with $u=-e_x^*$) is the full triangle of size $a_L+b$ by \eqref{eq:section}, since the two tight side equalities at each base vertex persist along its leaving edge.

One of the two facets through the $x$-edge reaches height $x=2$ in both summands. If both $x$-edges have length at least two, either facet works. Otherwise, at the endpoint of a length-one $x$-edge some incident edge increases $x$, since a local maximum of a linear functional on a polytope is global. This ascending edge lies in one of the two facets. Its counterpart in the other summand has the same direction and starts at height at least one. Call the common facet $t=0$.

Since $a_L\ge1$ and $a_L+b\ge2$, the sections of $B_\sigma$ at heights zero and one lie in the base and first triangle, respectively (Figure~\ref{fig:shear}). It remains to ensure that the two upper vertices $(2,1,0)$ and $(2,1,1)$ lie in each summand.

Fix $L$ and put $S=a_L+2b\ge3$. In the section $x=2$ the three side slacks are $y,t,S-y-t$. For each base vertex we can find a point there for which the two slacks vanishing at that vertex have sum at most one. Follow the leaving edge to height two if possible. If it stops at height one, take an ascending edge at its endpoint. The two slacks are still zero there. In the primitive edge basis at the endpoint, they are two of the three coordinate functions. The reverse of the leaving edge is their common zero direction. An ascending edge is one of the other two, so its primitive step increases the slacks by $1,0$ in some order. If the ascending primitive step has height increment $c\ge1$, take the fraction $1/c$ of that step to reach height two; the sum of the two slacks is then at most one. For a base vertex on $t=0$ the same construction works inside that facet, since it reaches height two.

At $x=2,t=0$ the two ends of the base side thus give points with $y\le1$ and $S-y\le1$, respectively. By convexity the section contains the entire interval $1\le y\le S-1$, including $y=1,2$. The remaining base vertex gives a point with $(y,t)=(Y,T)$, where $0\le Y\le1$ and $T\ge S-1\ge2$. At $t=1$ the segments from this point to $(1,0)$ and $(2,0)$ have $y$-coordinates $1+(Y-1)/T\le1$ and $2+(Y-2)/T\ge1$. Thus $(2,1,0),(2,1,1)\in L$. All eight vertices of $B_\sigma$ therefore belong to each translated summand, proving the assertion by convexity.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=0.83, line cap=round, line join=round, every node/.style={font=\small}]
\foreach \shift/\height in {0/0,4/1,8/2}{
  \begin{scope}[xshift=\shift cm]
    \draw[->,gray] (-.18,0)--(1.65,0) node[right] {$y$};
    \draw[->,gray] (0,-.18)--(0,1.55) node[above] {$t$};
    \node[below] at (0,-.10) {$0$};
    \node[below] at (1,-.10) {$1$};
    \node[left] at (-.06,1) {$1$};
    \ifnum\height=2
      \draw[gray!50,dotted] (0,1)--(1,1);
    \fi
    \node at (.65,-.70) {$x=\height$};
    \ifnum\height=0
      \draw[gray,dashed] (0,1)--(1,0);
      \draw[black,line width=1.5pt] (0,0)--(0,1);
      \fill (0,0) circle (2pt) (0,1) circle (2pt);
    \fi
    \ifnum\height=1
      \fill[gray!22] (0,0) rectangle (1,1);
      \draw[black,thick] (0,0) rectangle (1,1);
      \foreach \a in {0,1}{\foreach \b in {0,1}{\fill (\a,\b) circle (2pt);}}
    \fi
    \ifnum\height=2
      \draw[black,line width=1.5pt] (1,0)--(1,1);
      \fill (1,0) circle (2pt) (1,1) circle (2pt);
    \fi
  \end{scope}
}
\end{tikzpicture}
\caption{Integer-height sections of the sheared box in Lemma~\ref{lem:shear}: an edge, a square, and a parallel edge. The dashed diagonal marks the hypotenuse of the unimodular base triangle in the summand with $a_L=1$. The solid sets are sections of the box itself, not the full sections of either summand.}
\label{fig:shear}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:main} in dimension three]
Let $z\in(P+Q)\cap M$. We may assume Lemma~\ref{lem:two} does not apply. Boundary targets split on corresponding facets by the planar case. For an interior lattice target, $d_u$ is a positive integer for every primitive outer facet normal $u$ of the common fan.

Suppose $d_u=1$ at a facet that is a unimodular triangle in either summand. Apply the triangular-section assertion of Lemma~\ref{lem:shear} at corresponding vertices of this facet, translating the origins of the summands separately and $z$ by their sum. By Lemma~\ref{lem:section}, the section of the sum at height one is the sum of the first section of $P$ and the base of $Q$ (since $r_P(u)\ge1$). These are triangles of sizes $a_P+b$ and $a_Q$ in the common planar coordinates, so integral allocation as in the planar case gives the decomposition.

For all remaining targets, choose at each pair of corresponding vertices the unit cube of Lemma~\ref{lem:ordinary} if neither vertex lies on a unimodular triangular facet, and the common parallelepiped of Lemma~\ref{lem:shear} otherwise. The opposite corners are $(1,1,1)$ and $(2,1,1)$ in the respective corner coordinates. Both sets of generators are lattice bases, so they satisfy \eqref{eq:rank} with unit weights. The entry two occurs only in the height coordinate of a facet with $d_u\ge2$. Since the incident primitive outer normals are the negatives of the dual coordinate vectors, Lemma~\ref{lem:local} applies.
\end{proof}

\begin{corollary}
On a smooth projective toric threefold, multiplication of sections of any two ample line bundles is surjective. Every nonempty finite family of lattice three-polytopes with a common smooth normal fan admits integral decomposition in its Minkowski sum. In particular, smooth lattice three-polytopes and the Cayley polytope $\conv((P,0)\cup(Q,1))$ of any such pair have the integer decomposition property.
\end{corollary}
\begin{proof}
The first assertion follows from the monomial description in the introduction. Nonempty partial sums retain the common fan, so iteration proves the family assertion. Repetition gives the integer decomposition property, meaning that each lattice point of $kP$ is a sum of $k$ lattice points of $P$ for every positive integer $k$. At integer height $j$ in the $k$th dilate of the Cayley polytope, the section is $(k-j)P+jQ$. Apply the family assertion and append the corresponding heights zero and one.
\end{proof}
\section{Deeply smooth polytopes and higher dimensions}
A smooth lattice polytope $L$ is \emph{deeply smooth} \cite{CPS} if at every vertex $v$ the corner parallelepiped
\[
 v+\sum_{i=1}^{d}[0,g_{v,i}]
\]
is contained in $L$, where $g_{v,1},\ldots,g_{v,d}$ are the primitive inward edge directions at $v$. Every face of a deeply smooth polytope is deeply smooth in its affine lattice: the corner parallelepiped in the face is obtained by setting the coordinates of the directions transverse to that face equal to zero.

The following consequence of Lemma~\ref{lem:local} was pointed out by Francisco Santos.
\begin{corollary}\label{cor:deep}
Let $P,Q\subset M_{\R}$ be deeply smooth full-dimensional lattice polytopes of arbitrary dimension with the same normal fan. Then $(P,Q)$ is IDP.
\end{corollary}
\begin{proof}
We induct on the dimension, with dimension zero immediate. For an interior lattice point $z\in P+Q$, the facet slacks $d_u$ in Lemma~\ref{lem:local} are positive integers. At corresponding vertices $p_\sigma,q_\sigma$, choose the common corner box $B_\sigma=\sum_{i=1}^{d}[0,g_{\sigma,i}]$, where the $g_{\sigma,i}$ are the shared primitive inward edge directions. Deep smoothness gives the required two containments. The generators form a lattice basis and hence satisfy \eqref{eq:rank} with unit weights. For every incident primitive outer normal $u$, smoothness gives $-u(\sum_i g_{\sigma,i})=1\le d_u$. Lemma~\ref{lem:local} therefore yields an integral decomposition.

If $z$ is on the boundary, choose a primitive outer facet normal $u$ such that $z\in P^u+Q^u$, where $P^u,Q^u$ are the corresponding exposed facets. Translate these facets by lattice vertices $p\in P^u$ and $q\in Q^u$, respectively, and work in the rank-$d-1$ lattice $M\cap\ker u$. The translated facets are deeply smooth, have the same normal fan in this space, and their sum contains $z-p-q$. The induction hypothesis gives an integral decomposition there. Translating back proves the assertion.
\end{proof}

\paragraph{Higher-dimensional targets.}
Lemma~\ref{lem:local} is dimension-independent and gives a quantitative condition on the facet slacks of a target. In particular, if common corner zonotopes satisfying \eqref{eq:rank} can be chosen at all corresponding vertices, the numbers $-u(D_\sigma)$ determine sufficient slack thresholds. Boundary targets reduce to lower-dimensional corresponding faces. For targets at slack one, Lemma~\ref{lem:section} expresses the relevant section as a sum of a facet and a first displaced section; the latter may have a coarser normal fan. Thus the lower-dimensional ample--nef case of Conjecture~\ref{conj:oda}, when available, also treats such targets. In higher dimensions, a natural direction is to find local boxes with controlled opposite corners and to analyze the intermediate slacks not covered by these reductions. In dimension four, the local geometry and the required boxes may differ from those in dimension three.

\noindent\textbf{Lean 4 code for the three-dimensional result.}\\
\url{https://github.com/LearnChtholly/oda-smooth-3d-lean}.

\subsection*{Acknowledgments}
The author is deeply grateful to Francisco Santos for his careful reading of successive versions of this manuscript and for his valuable mathematical comments and suggestions. His initial observations concerning the indexing of the generators helped improve the clarity of the covering argument. His subsequent interpretation of the weight conditions in terms of matroid base polytopes provided an insightful combinatorial perspective on the covering theorem. The author also thanks him for suggesting the terminology of prismatoids, pointing out an alternative argument based on the stronger two-dimensional result, and recommending improvements to the presentation of the previously known low-dimensional cases. He also suggested a clearer formulation of Oda's conjecture and its relation to the existing literature, identified the arbitrary-dimensional consequence for deeply smooth polytopes in Corollary~\ref{cor:deep}, and pointed out how the local criterion might guide an extension to dimension four. His generous time and constructive feedback have substantially improved the exposition and broadened the scope of this paper.

\subsection*{Declaration of AI Assistance}
The author used GPT-6.3 Astra to explore mathematical ideas, develop proofs and polish the manuscript. GPT-6.3 Astra, Gemini 4 Neon and Claude Opus 5.5 assisted with the Lean formalization and its verification. The author directed the research and verification and takes responsibility for the manuscript.

\end{document}